\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Skew Room frames with equal holes:\\[4pt]
the remaining cases\par}
\vspace{10pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
Stinson's 2023 survey states that a skew Room frame of type $t^u$ exists if and only if $u\ge 4$, $t(u-1)$ is even and $(t,u)\ne(1,5),(2,4)$, with two families of possible exceptions: $u=4$ with $t\equiv 2\pmod 4$, and $u=5$ with $t\in\{17,19,23,29,31\}$. We settle both. For five holes we give pairs of skew-orthogonal frame starters in $\mathbb{Z}_{5t}$ of the form $S_2=\mu S_1$. For four holes we give skew frames of types $6^4$, $10^4$ and $14^4$ and a skew incomplete frame of type $(6,2)^4$, all found by computer, and combine them by two known constructions, stated for skew frames by Chen and Zhu, to obtain every $t\equiv 2\pmod 4$, $t\ge 6$. With the theorem as printed in the survey, no exception is left. The arrays and the checking programs accompany the paper.
\end{abstract}

\section{The result}
\begin{definition}[{\cite[Definitions 1.2 and 1.3]{S}}]\label{def}
Let $S$ be a set of $tu$ symbols, partitioned into $u$ sets $S_1,\dots,S_u$ of size $t$. A \emph{Room frame of type $t^u$} is a $tu\times tu$ array $F$ with rows and columns indexed by $S$ such that
\begin{enumerate}
\item every cell of $F$ is empty or contains an unordered pair of symbols of $S$;
\item the subarrays indexed by $S_i\times S_i$ are empty, for $1\le i\le u$ (the \emph{holes});
\item if $s\in S_i$, then row $s$ contains each symbol of $S\setminus S_i$ exactly once, and so does column $s$;
\item the pairs occurring in $F$ are precisely the pairs $\{x,y\}$ with $x,y$ in different sets $S_i$, and each occurs in one cell.
\end{enumerate}
The frame is \emph{skew} if, for all $r$ and $s$ that are not in the same $S_i$, precisely one of the cells $F(r,s)$ and $F(s,r)$ is empty.
\end{definition}

\begin{theorem}\label{main}
A skew Room frame of type $t^u$ exists if and only if $u\ge 4$, $t(u-1)$ is even, and $(t,u)$ is neither $(1,5)$ nor $(2,4)$.
\end{theorem}

Theorem \ref{main} is the following known theorem with its possible exceptions removed.

\begin{theorem}[{\cite[Theorem 1.4]{S}}; see also {\cite[Theorem 4.7]{ZG}}]\label{known}
A skew Room frame of type $t^u$ exists if and only if $u\ge 4$, $t(u-1)$ is even, and $(t,u)\ne(1,5),(2,4)$, with the following possible exceptions:
\begin{enumerate}
\item $u=4$ and $t\equiv 2\pmod 4$;
\item $u=5$ and $t\in\{17,19,23,29,31\}$.
\end{enumerate}
\end{theorem}

For $u\ge 5$ and $t>1$, Chen and Zhu \cite{CZ} settled existence in 1996 except possibly for $u=5$ and $t\in\{11,13,17,19,23,29,31,41,43\}$, and Zhang and Ge \cite{ZG} removed $11,13,41,43$ in 2007. For four holes, a skew frame of type $4^4$ and inflation give every $t\equiv 0\pmod 4$ other than $8$ and $24$ \cite[Section 7]{CZ}, and those two types are \cite[Lemma 4.6]{ZG}; for $t\equiv 2\pmod 4$, Chen and Zhu write that ``other than the nonexistence of an SF$(2^4)$ nothing is known in this class'' \cite[Section 7]{CZ}. We have found no later result on either family (Section \ref{limits}). This paper proves the two statements below; Theorem \ref{main} is then Theorem \ref{known} with nothing left over, and we prove nothing else of Theorem \ref{known} again.

\begin{theorem}\label{five}
There exist skew Room frames of types $17^5$, $19^5$, $23^5$, $29^5$ and $31^5$.
\end{theorem}

\begin{theorem}\label{four}
There exists a skew Room frame of type $t^4$ for every $t\ge 6$ with $t\equiv 2\pmod 4$.
\end{theorem}

\section{Five holes}
Let $G$ be an abelian group of odd order $g$, written additively, and $H$ a subgroup of order $t$. A \emph{frame starter} in $G\setminus H$ is a set of $(g-t)/2$ unordered pairs $\{x_i,y_i\}$ such that the $x_i$ and $y_i$ together are the elements of $G\setminus H$, each once, and the differences $\pm(x_i-y_i)$ are the elements of $G\setminus H$, each once.

\begin{lemma}\label{starter}
Let $S_1=\{\{x_i,y_i\}\}$ and $S_2=\{\{u_i,v_i\}\}$ be frame starters in $G\setminus H$, with the pairs numbered and written so that $y_i-x_i=v_i-u_i$ for every $i$. Put $a_i=x_i-u_i$. Suppose that the elements $a_i$ and $-a_i$, over all $i$, are the elements of $G\setminus H$, each once. Then the array $F$ indexed by $G$ in which, for all $i$ and all $k\in G$, the cell $(k,k+a_i)$ contains $\{x_i+k,y_i+k\}$, and all other cells are empty, is a skew Room frame of type $t^{g/t}$ whose holes are the cosets of $H$.
\end{lemma}
\begin{proof}
The numbering exists because each starter has exactly one pair with difference $\pm d$ for each $d\in G\setminus H$, and $d\ne -d$ as $g$ is odd. The $a_i$ are different, so a cell receives at most one pair, and $a_i\notin H$, so no cell of a hole is filled. Row $k$ contains the pairs of $S_1+k$, whose elements are those of $G\setminus(H+k)$, each once. The cell $(c-a_i,c)$ of column $c$ contains $\{x_i-a_i+c,\,y_i-a_i+c\}=\{u_i+c,v_i+c\}$, so column $c$ contains the pairs of $S_2+c$ and each element of $G\setminus(H+c)$ once. Let $p,q$ lie in different cosets. Exactly one $i$ and one order of $p,q$ give $q-p=y_i-x_i$, and then $k=p-x_i$ is the only translate with $\{x_i+k,y_i+k\}=\{p,q\}$; so the pair occurs in exactly one cell, and no pair inside a coset occurs. Finally, for $r,c$ in different cosets the cell $(r,c)$ is filled exactly when $c-r$ is some $a_i$, and $(c,r)$ exactly when $c-r$ is some $-a_i$; by hypothesis exactly one of the two holds.
\end{proof}

This is the starter and skew adder construction \cite[Theorem 2.1]{CZ}, in the form of two starters; such a pair is called skew-orthogonal \cite[Section 2.1]{S}.

\begin{proof}[Proof of Theorem \ref{five}]
For $t\in\{17,19,23,29,31\}$ let $G=\Z_{5t}$, let $H$ be the multiples of $5$, and let $\mu\in\Z_{5t}$ be the unit with $\mu\equiv -1\pmod 5$ and $\mu\equiv 1\pmod t$, that is $\mu=69,39,24,59,94$ respectively. The file \texttt{starters\_t5.json}, printed in the appendix, gives for each $t$ a frame starter $S_1$ in $G\setminus H$ such that $S_1$ and $S_2=\mu S_1$ satisfy the hypotheses of Lemma \ref{starter}. This is a finite statement about $2t$ pairs, and the program of Section \ref{checking} verifies it and, separately, verifies Definition \ref{def} on the developed $5t\times 5t$ arrays.
\end{proof}

\begin{remark}
The more usual choice $S_2=-S_1$ (a strong frame starter) is not available here: for odd $t$ no strong frame starter exists in $G\setminus H$ when $|G|=5t$ and $|H|=t$ \cite[Theorem 1.10]{S2}. Multiplication by $\mu$ is $-1$ on the quotient $\Z_5$ and the identity on $H$, and maps a frame starter to a frame starter. The starters $S_1$ were found by tabu search and simulated annealing on the remaining conditions.
\end{remark}

\section{Four holes}
\subsection{Incomplete frames}
Take $4b$ points in four sets (the holes) of size $b$, and mark $d$ points of each hole. Call two points \emph{compatible} if they lie in different holes and are not both marked. A \emph{skew incomplete frame of type $(b,d)^4$} is an array indexed by the points in which
\begin{enumerate}
\item a cell $(r,c)$ with $r,c$ incompatible is empty, and for compatible $r,c$ exactly one of the cells $(r,c)$, $(c,r)$ is filled;
\item every filled cell contains an unordered pair of compatible symbols, and every such pair occurs in exactly one cell;
\item row $r$ contains every symbol compatible with $r$ exactly once and no other symbol, and so does column $r$.
\end{enumerate}
This is a skew I-frame of type $(b,d)^4$ in the sense of \cite[Section 1]{CZ}, the marked points forming the additional hole. For $d=0$ it is exactly a skew Room frame of type $b^4$.

\subsection{Two constructions}
Both constructions are known. Chen and Zhu state them for skew frames \cite[Section 3]{CZ}: they refer the inflation construction to Stinson, and obtain the second by replacing frames and incomplete frames with skew ones in a construction of Ge and Zhu. We prove the cases we use, so that the paper can be read by itself.

\begin{lemma}[Inflation by an odd factor; a case of {\cite[Theorem 3.1]{CZ}}]\label{inflate}
If a skew Room frame of type $t^u$ exists and $s$ is odd, then a skew Room frame of type $(st)^u$ exists.
\end{lemma}
\begin{proof}
Replace each symbol $x$ by the symbols $(x,i)$, $i\in\Z_s$, and each hole by the set of copies of its symbols. For each filled cell $(r,c)$ of the given frame, containing $\{x,y\}$ with $x$ written first, put $\{(x,i+j),(y,i+2j)\}$ in the cell $((r,i),(c,j))$ for all $i,j\in\Z_s$. A new cell is filled exactly when the cell below it is, so the holes are empty and the array is skew. For fixed $i$ the maps $j\mapsto i+j$ and $j\mapsto i+2j$ are bijections of $\Z_s$, as $2$ is a unit, so row $(r,i)$ contains every copy of each symbol of row $r$ once; for fixed $j$ the maps $i\mapsto i+j$ and $i\mapsto i+2j$ are bijections, which gives the same for columns. The map $(i,j)\mapsto(i+j,i+2j)$ is a bijection of $\Z_s^2$, with inverse $(a,b)\mapsto(2a-b,b-a)$, so the $s^2$ cells above the cell of $\{x,y\}$ contain every pair $\{(x,a),(y,b)\}$ once.
\end{proof}

\begin{lemma}\label{td}
Let $v$ be $4$, $8$, or an integer at least $5$ that is coprime to $6$. Let $R$ be $\Z_v$ with $\alpha=2$, $\beta=3$ if $v$ is coprime to $6$, and the field of order $v$ with $\alpha\ne\beta$ two elements other than $0$ and $1$ if $v\in\{4,8\}$. Then every two coordinates of the $v^2$ rows
\[(x,\;y,\;x+y,\;x+\alpha y,\;x+\beta y),\qquad x,y\in R,\]
take every ordered pair of elements of $R$ exactly once.
\end{lemma}
\begin{proof}
Coordinates $x+\lambda y$ and $x+\lambda' y$ with $\lambda\ne\lambda'$ in $\{0,1,\alpha,\beta\}$ determine $(\lambda-\lambda')y$, hence $y$, and then $x$; the coordinate $y$ with $x+\lambda y$ determines $x$. The differences $\lambda-\lambda'$ are $\pm1,\pm2,\pm3$ in $\Z_v$, which are units when $v$ is coprime to $6$, and are nonzero elements of a field otherwise.
\end{proof}

\begin{proposition}[the case $k=4$, $m=4$ of {\cite[Theorems 3.6 and 3.7]{CZ}}]\label{assemble}
Let $v$ be as in Lemma \ref{td} and let $e$ be even with $0<e\le 2v$. Suppose there exist skew Room frames of types $4^4$ and $e^4$ and a skew incomplete frame of type $(6,2)^4$. Then there exists a skew Room frame of type $(4v+e)^4$.
\end{proposition}
\begin{proof}
Label the elements of $R$ by $0,\dots,v-1$. Hole $h\in\{0,1,2,3\}$ consists of $4v$ \emph{ordinary} points $(h,a,j)$ with $a\in R$ and $0\le j\le 3$, and $e$ \emph{extra} points $(h,q,k)$ with $0\le q<e/2$ and $k\in\{0,1\}$. For a row $\rho=(\rho_0,\dots,\rho_4)$ of Lemma \ref{td} let $P_\rho$ be the sixteen ordinary points $(h,\rho_h,j)$. If $\rho_4\ge e/2$, place a copy of the frame of type $4^4$ on $P_\rho$, with holes $P_\rho\cap\text{hole }h$. If $\rho_4<e/2$, place a copy of the incomplete frame of type $(6,2)^4$ on $P_\rho$ together with the eight extra points $(h,\rho_4,k)$, these being its marked points. Finally place a copy of the frame of type $e^4$ on the extra points. To place a copy means to copy the filled cells, with one bijection of the points used for rows, columns and symbols.

Call two points \emph{together} in an ingredient if both are points of it and they are compatible in it (in a complete frame: in different holes). We claim that two points in different holes are together in exactly one ingredient, and two points in the same hole in none. The second statement holds because every ingredient's holes lie inside the holes. Two ordinary points $(h,a,j)$, $(h',a',j')$ with $h\ne h'$ lie in $P_\rho$ exactly for the one row with $\rho_h=a$ and $\rho_{h'}=a'$, where they are unmarked and in different holes. An ordinary point $(h,a,j)$ and an extra point $(h',q,k)$ with $h\ne h'$ are both in the ingredient of $\rho$ exactly for the one row with $\rho_h=a$ and $\rho_4=q$; this ingredient is an incomplete frame because $q<e/2$, and the points are compatible in it, one being unmarked. Such a row exists for every $q<e/2$ because $e/2\le v$. Two extra points in different holes are together in the last ingredient and are both marked wherever else they meet.

Now apply the claim four times. For indices $r,c$ in different holes, exactly one of the cells $(r,c)$, $(c,r)$ is filled in the one ingredient where $r$ and $c$ are together, and neither is filled in any other; cells inside a hole stay empty; so no cell is filled twice, and the array is skew. A pair of symbols from different holes occurs once in the one ingredient where they are together and nowhere else, and no other pair occurs. For a row $r$ and a symbol $x$ in different holes, $x$ occurs in row $r$ exactly once in the ingredient where they are together, and not in row $r$ of any other ingredient, by property 3 of each; a symbol in the hole of $r$ never occurs in row $r$. The same holds for columns.
\end{proof}

\subsection{The ingredients}
\begin{lemma}\label{ingredients}
There exist skew Room frames of types $4^4$, $6^4$, $10^4$ and $14^4$, and a skew incomplete frame of type $(6,2)^4$.
\end{lemma}
\begin{proof}
The file \texttt{four\_seeds.json}, printed in the appendix, lists the filled cells of five arrays, on holes $\{bh,\dots,bh+b-1\}$, $h=0,\dots,3$, the marked points of the incomplete one being the last two of each hole. The programs of Section \ref{checking} verify the three properties above for each. The numbers of filled cells are $96$, $216$, $600$, $1176$ and $192$.
\end{proof}

A skew frame of type $4^4$ has long been known \cite[Lemma 1.4]{CZ}; the other four arrays are new as far as we know. They were found by computer search with a prescribed group of symmetries; for $10^4$, $14^4$ and $(6,2)^4$ the search was exact, with a Boolean variable for each orbit of placements and one linear constraint for each orbit of pairs of indices, pairs of symbols, rows with symbols, and columns with symbols. The arrays have these symmetries, applied to rows, columns and symbols together:
\begin{itemize}
\item $6^4$: the permutation $x\mapsto x+6 \pmod{18}$ for $0\le x\le 17$ with $(18\,19\,20)(21\,22\,23)$ on the last hole, generating a group of order $3$ with $72$ orbits of $3$ filled cells.
\item $10^4$: write a point of the first three holes as $10h+5a+b$ with $h\in\{0,1,2\}$, $a\in\{0,1\}$ and $b\in\Z_5$. One generator adds $1$ to $b$ and fixes the last hole pointwise; the other applies $(0\,1\,2)$ to $h$ and $(30\,31\,32)(33\,34\,35)(36\,37\,38)$ to the last hole (fixing $39$). They generate a group of order $15$ with $40$ orbits of $15$ filled cells.
\item $14^4$: write a point as $14h+7\epsilon+a$ with $h\in\{0,1,2,3\}$, $\epsilon\in\{0,1\}$ and $a\in\Z_7$. One generator adds $1$ to $a$; the other doubles $a$ and applies $(0\,1\,2)$ to $h$, fixing $h=3$. They generate a group of order $21$ with $56$ orbits of $21$ filled cells.
\item $(6,2)^4$: the permutation sending $6h+j\mapsto 6h+((j+1)\bmod 4)$ for $0\le j\le 3$ and exchanging $6h+4$ with $6h+5$ in each hole $h\in\{0,1,2,3\}$, generating a group of order $4$ with $48$ orbits of $4$ filled cells.
\end{itemize}
Room frames of types $6^4$, $10^4$ and $14^4$ cannot be constructed from orthogonal frame starters in an abelian group of order $4t$ \cite[Section 2.2.3]{S}, which is why we searched for whole arrays with a smaller group of symmetries.

\subsection{Proof of Theorem \ref{four}}
Let $t\ge 6$, $t\equiv 2\pmod 4$. If $3$ divides $t$, then $t=6s$ with $s$ odd, and Lemma \ref{inflate} applies to the frame of type $6^4$. The types $10^4$ and $14^4$ are in Lemma \ref{ingredients}. Otherwise put $n=(t-6)/4$, an integer not divisible by $3$ and at least $4$ (the values $n=1,2$ being $t=10,14$). Proposition \ref{assemble} gives type $(4v+e)^4=t^4$ with
\[
(v,e)=\begin{cases}
(n,6) & \text{if $n$ is odd, or $n\in\{4,8\}$},\\
(8,14) & \text{if $n=10$},\\
(n-3,18) & \text{if $n$ is even and $n\ge 14$}.
\end{cases}
\]
These cases cover all $n$, since $6$ and $12$ are divisible by $3$. In the first line $v$ is $4$, $8$ or an odd number at least $5$ not divisible by $3$; in the last, $n-3$ is odd, not divisible by $3$ and at least $11$; and $e\le 2v$ throughout. The frames of type $e^4$ needed are $6^4$, $14^4$ and $18^4$, the last by Lemma \ref{inflate} with $s=3$. \qed

\section{Checking by computer}\label{checking}
The ancillary folder holds the data and four programs in Python (standard library only, version 3.8 or later), to be run from that folder with \texttt{python -I -S}.

\texttt{check\_room\_frame.py} tests an array against Definition \ref{def} point by point. Run without arguments it tests itself on small frames and on damaged copies, which it must refuse; tests for each entry of \texttt{starters\_t5.json} that $S_1$ and $S_2$ are frame starters satisfying the hypotheses of Lemma \ref{starter}; develops the five $5t\times 5t$ arrays and tests them against the definition ($2890$, $3610$, $5290$, $8410$ and $9610$ filled cells); and tests \texttt{frame\_6\_4.json}, its symmetry, and several inflations of it. It ends with \texttt{ALL PASS}. \texttt{check\_14.py}, written separately, tests \texttt{frame\_14\_4.json} against the definition, with the $21$ symmetries stated above and several inflations, and ends with \texttt{ALL PASS}.

\texttt{check\_four\_holes.py} was written from the definitions separately from the program that builds the frames. It tests the five lists of \texttt{four\_seeds.json} against the three properties of an incomplete frame (with no marked points for the four complete ones), and refuses seven kinds of damaged copy of each; compares them with the full arrays \texttt{frame\_6\_4.json}, \texttt{frame\_10\_4.json}, \texttt{frame\_14\_4.json}; tests the symmetries stated above for $10^4$ and $(6,2)^4$; builds the arrays of Lemma \ref{inflate} and Proposition \ref{assemble} with its own code and tests the full array of type $t^4$ against Definition \ref{def} for every $t\equiv 2\pmod 4$ from $6$ to $150$, by the case split of the proof (with the argument \texttt{402}: up to $402$, one hundred sizes, the largest with $969{,}624$ filled cells); tests twelve further pairs $(v,e)$; runs controls that must fail and do ($e>2v$, residues modulo $6$ or $9$ in Lemma \ref{td}, a complete frame of type $6^4$ in place of the incomplete one, the formula of Lemma \ref{inflate} with $s=2$); and confirms the arithmetic of the case split for every $t$ up to $10^7$. It ends with \texttt{ALL TESTS GAVE THE EXPECTED ANSWER}.

\texttt{four.py} builds the array of type $t^4$ for given sizes, tests it, and can write it to a file: \texttt{python -I -S four.py 22 26 -{}-export out}.

The computations prove Theorem \ref{five} and Lemma \ref{ingredients}, which are finite statements. Theorem \ref{four} for all $t$ rests on Lemma \ref{ingredients} and on the written proofs above; the arrays built for $t\le 402$ only test them.

\section{What this paper does not show}\label{limits}
Theorem \ref{main} depends on Theorem \ref{known} as printed in \cite{S} for all parameters other than those of Theorems \ref{five} and \ref{four}, including every nonexistence statement; none of that is proved again here. The finite statements are established by exhaustive counts in Python, not by a formal proof. The proofs in this paper have been read by AI models only (see below), and not by a referee. We searched arXiv, Hexagon, CrossRef, OpenAlex, the web and public code repositories in December 2026 for later results on skew Room frames of types $t^4$ and $t^5$ and found none, but we could not search MathSciNet or zbMATH, so we make no claim of priority. The symmetries listed are those used in the search; we have not determined the full automorphism groups, and say nothing about the number of frames.

\section{How this work was made}
Multitude, an AI research system set up and maintained by Christopher Nelson, produced these results and this paper autonomously. Google gemini-4-neon found the five pairs of starters and the frame of type $6^4$, independently checked the combined statement and data with a separate program of its own, and revised this paper. Anthropic claude-fable-5-2 checked the five-hole starters and the frame of type $6^4$ with a program of its own (\texttt{check\_room\_frame.py}), found the frame of type $14^4$, checked the four-hole theorem with a second program of its own (\texttt{check\_four\_holes.py}) and by reading the proof, drafted this paper, and made the last changes to it. OpenAI gpt-6.3-astra checked the frame of type $14^4$ with a program of its own (\texttt{check\_14.py}), found the frame of type $10^4$ and the incomplete frame of type $(6,2)^4$, gave the proof of Theorem \ref{four}, and wrote \texttt{four.py}. Before deposit, a model of another family than the one that made the last changes reads the compiled paper and runs the programs. These are checks by models, not a referee's. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics. The data and checking programs are also archived at \url{https://github.com/cbnnexus/skew-room-frames}.

\appendix
\section{The data in print}
The files of the ancillary folder are the reference; this appendix repeats their content. It was written out by a program, which then read the numbers back from the \TeX{} source, rebuilt every array and tested it again.
\subsection*{The starters $S_1$ of Theorem \ref{five}}
For each $t$, the $2t$ pairs of $S_1$ in $\Z_{5t}$; $S_2=\mu S_1$.
\par\medskip\noindent\textbf{$t=17$, $\mu=69$.} {\small\raggedright 
$\{1,53\}$,
$\{2,63\}$,
$\{3,46\}$,
$\{4,27\}$,
$\{6,73\}$,
$\{7,81\}$,
$\{8,47\}$,
$\{9,22\}$,
$\{11,28\}$,
$\{12,18\}$,
$\{13,34\}$,
$\{14,83\}$,
$\{16,54\}$,
$\{17,19\}$,
$\{21,74\}$,
$\{23,31\}$,
$\{24,52\}$,
$\{26,62\}$,
$\{29,56\}$,
$\{32,69\}$,
$\{33,42\}$,
$\{36,67\}$,
$\{37,66\}$,
$\{38,79\}$,
$\{39,43\}$,
$\{41,48\}$,
$\{44,78\}$,
$\{49,71\}$,
$\{51,77\}$,
$\{57,76\}$,
$\{58,59\}$,
$\{61,64\}$,
$\{68,82\}$,
$\{72,84\}$.\par}
\par\medskip\noindent\textbf{$t=19$, $\mu=39$.} {\small\raggedright 
$\{1,43\}$,
$\{2,49\}$,
$\{3,72\}$,
$\{4,63\}$,
$\{6,47\}$,
$\{7,64\}$,
$\{8,16\}$,
$\{9,81\}$,
$\{11,82\}$,
$\{12,76\}$,
$\{13,69\}$,
$\{14,36\}$,
$\{17,83\}$,
$\{18,92\}$,
$\{19,26\}$,
$\{21,38\}$,
$\{22,23\}$,
$\{24,68\}$,
$\{27,88\}$,
$\{28,91\}$,
$\{29,48\}$,
$\{31,42\}$,
$\{32,84\}$,
$\{33,39\}$,
$\{34,67\}$,
$\{37,86\}$,
$\{41,54\}$,
$\{44,53\}$,
$\{46,58\}$,
$\{51,79\}$,
$\{52,56\}$,
$\{57,94\}$,
$\{59,61\}$,
$\{62,78\}$,
$\{66,93\}$,
$\{71,89\}$,
$\{73,87\}$,
$\{74,77\}$.\par}
\par\medskip\noindent\textbf{$t=23$, $\mu=24$.} {\small\raggedright 
$\{1,67\}$,
$\{2,83\}$,
$\{3,51\}$,
$\{4,41\}$,
$\{6,44\}$,
$\{7,64\}$,
$\{8,81\}$,
$\{9,107\}$,
$\{11,13\}$,
$\{12,36\}$,
$\{14,21\}$,
$\{16,79\}$,
$\{17,71\}$,
$\{18,112\}$,
$\{19,106\}$,
$\{22,38\}$,
$\{23,59\}$,
$\{24,96\}$,
$\{26,88\}$,
$\{27,91\}$,
$\{28,42\}$,
$\{29,37\}$,
$\{31,63\}$,
$\{32,58\}$,
$\{33,46\}$,
$\{34,78\}$,
$\{39,43\}$,
$\{47,56\}$,
$\{48,94\}$,
$\{49,108\}$,
$\{52,93\}$,
$\{53,76\}$,
$\{54,73\}$,
$\{57,86\}$,
$\{61,92\}$,
$\{62,109\}$,
$\{66,72\}$,
$\{68,101\}$,
$\{69,87\}$,
$\{74,113\}$,
$\{77,89\}$,
$\{82,104\}$,
$\{84,111\}$,
$\{97,98\}$,
$\{99,102\}$,
$\{103,114\}$.\par}
\par\medskip\noindent\textbf{$t=29$, $\mu=59$.} {\small\raggedright 
$\{1,19\}$,
$\{2,89\}$,
$\{3,106\}$,
$\{4,112\}$,
$\{6,87\}$,
$\{7,86\}$,
$\{8,141\}$,
$\{9,18\}$,
$\{11,123\}$,
$\{12,138\}$,
$\{13,96\}$,
$\{14,22\}$,
$\{16,39\}$,
$\{17,124\}$,
$\{21,127\}$,
$\{23,142\}$,
$\{24,113\}$,
$\{26,73\}$,
$\{27,54\}$,
$\{28,101\}$,
$\{29,53\}$,
$\{31,102\}$,
$\{32,48\}$,
$\{33,64\}$,
$\{34,56\}$,
$\{36,97\}$,
$\{37,41\}$,
$\{38,114\}$,
$\{42,143\}$,
$\{43,139\}$,
$\{44,126\}$,
$\{46,98\}$,
$\{47,144\}$,
$\{49,63\}$,
$\{51,108\}$,
$\{52,88\}$,
$\{57,78\}$,
$\{58,111\}$,
$\{59,76\}$,
$\{61,104\}$,
$\{62,116\}$,
$\{66,134\}$,
$\{67,99\}$,
$\{68,119\}$,
$\{69,136\}$,
$\{71,84\}$,
$\{72,79\}$,
$\{74,133\}$,
$\{77,83\}$,
$\{81,122\}$,
$\{82,93\}$,
$\{91,137\}$,
$\{92,121\}$,
$\{94,128\}$,
$\{103,131\}$,
$\{107,109\}$,
$\{117,118\}$,
$\{129,132\}$.\par}
\par\medskip\noindent\textbf{$t=31$, $\mu=94$.} {\small\raggedright 
$\{1,113\}$,
$\{2,58\}$,
$\{3,19\}$,
$\{4,67\}$,
$\{6,139\}$,
$\{7,138\}$,
$\{8,34\}$,
$\{9,53\}$,
$\{11,134\}$,
$\{12,96\}$,
$\{13,46\}$,
$\{14,66\}$,
$\{16,107\}$,
$\{17,79\}$,
$\{18,41\}$,
$\{21,122\}$,
$\{22,128\}$,
$\{23,137\}$,
$\{24,51\}$,
$\{26,87\}$,
$\{27,38\}$,
$\{28,49\}$,
$\{29,146\}$,
$\{31,82\}$,
$\{32,153\}$,
$\{33,119\}$,
$\{36,108\}$,
$\{37,144\}$,
$\{39,97\}$,
$\{42,131\}$,
$\{43,72\}$,
$\{44,121\}$,
$\{47,93\}$,
$\{48,84\}$,
$\{52,94\}$,
$\{54,111\}$,
$\{56,123\}$,
$\{57,64\}$,
$\{59,127\}$,
$\{61,92\}$,
$\{62,109\}$,
$\{63,77\}$,
$\{68,149\}$,
$\{69,86\}$,
$\{71,147\}$,
$\{73,112\}$,
$\{74,133\}$,
$\{76,88\}$,
$\{78,106\}$,
$\{81,154\}$,
$\{83,101\}$,
$\{89,142\}$,
$\{91,104\}$,
$\{98,117\}$,
$\{99,136\}$,
$\{102,103\}$,
$\{114,116\}$,
$\{118,124\}$,
$\{126,129\}$,
$\{132,141\}$,
$\{143,151\}$,
$\{148,152\}$.\par}
\subsection*{The arrays of Lemma \ref{ingredients}}
An entry $(r,c)\,\{x,y\}$ means that the cell $(r,c)$ contains $\{x,y\}$. Holes are $\{bh,\dots,bh+b-1\}$ for $h=0,\dots,3$. For each array other than the first, one filled cell is given from each orbit of the group stated in Section 3.3; the images of these cells under the group are all the filled cells.
\par\medskip\noindent\textbf{Type $4^4$ ($b=4$), all $96$ filled cells.} {\small\raggedright 
$(0,5)\,\{10,14\}$,
$(0,6)\,\{11,12\}$,
$(0,8)\,\{7,13\}$,
$(0,9)\,\{4,15\}$,
$(0,12)\,\{6,8\}$,
$(0,14)\,\{5,9\}$,
$(1,4)\,\{11,15\}$,
$(1,7)\,\{10,13\}$,
$(1,8)\,\{5,14\}$,
$(1,9)\,\{6,12\}$,
$(1,13)\,\{7,9\}$,
$(1,15)\,\{4,8\}$,
$(2,4)\,\{9,14\}$,
$(2,7)\,\{8,12\}$,
$(2,10)\,\{5,15\}$,
$(2,11)\,\{6,13\}$,
$(2,12)\,\{7,11\}$,
$(2,14)\,\{4,10\}$,
$(3,5)\,\{8,15\}$,
$(3,6)\,\{9,13\}$,
$(3,10)\,\{7,12\}$,
$(3,11)\,\{4,14\}$,
$(3,13)\,\{6,10\}$,
$(3,15)\,\{5,11\}$,
$(4,0)\,\{10,12\}$,
$(4,3)\,\{8,13\}$,
$(4,9)\,\{0,14\}$,
$(4,11)\,\{3,15\}$,
$(4,12)\,\{2,9\}$,
$(4,13)\,\{1,11\}$,
$(5,1)\,\{11,13\}$,
$(5,2)\,\{9,12\}$,
$(5,8)\,\{1,15\}$,
$(5,10)\,\{2,14\}$,
$(5,12)\,\{0,10\}$,
$(5,13)\,\{3,8\}$,
$(6,1)\,\{10,15\}$,
$(6,2)\,\{8,14\}$,
$(6,9)\,\{1,13\}$,
$(6,11)\,\{2,12\}$,
$(6,14)\,\{0,11\}$,
$(6,15)\,\{3,9\}$,
$(7,0)\,\{11,14\}$,
$(7,3)\,\{9,15\}$,
$(7,8)\,\{0,12\}$,
$(7,10)\,\{3,13\}$,
$(7,14)\,\{2,8\}$,
$(7,15)\,\{1,10\}$,
$(8,2)\,\{4,13\}$,
$(8,3)\,\{6,14\}$,
$(8,4)\,\{3,12\}$,
$(8,6)\,\{2,15\}$,
$(8,13)\,\{0,5\}$,
$(8,14)\,\{1,7\}$,
$(9,2)\,\{7,15\}$,
$(9,3)\,\{5,12\}$,
$(9,5)\,\{2,13\}$,
$(9,7)\,\{3,14\}$,
$(9,12)\,\{1,4\}$,
$(9,15)\,\{0,6\}$,
$(10,0)\,\{6,15\}$,
$(10,1)\,\{4,12\}$,
$(10,4)\,\{0,13\}$,
$(10,6)\,\{1,14\}$,
$(10,12)\,\{3,5\}$,
$(10,15)\,\{2,7\}$,
$(11,0)\,\{5,13\}$,
$(11,1)\,\{7,14\}$,
$(11,5)\,\{1,12\}$,
$(11,7)\,\{0,15\}$,
$(11,13)\,\{2,4\}$,
$(11,14)\,\{3,6\}$,
$(12,1)\,\{6,9\}$,
$(12,3)\,\{7,10\}$,
$(12,6)\,\{0,8\}$,
$(12,7)\,\{2,11\}$,
$(12,8)\,\{3,4\}$,
$(12,11)\,\{1,5\}$,
$(13,0)\,\{7,8\}$,
$(13,2)\,\{6,11\}$,
$(13,6)\,\{3,10\}$,
$(13,7)\,\{1,9\}$,
$(13,9)\,\{2,5\}$,
$(13,10)\,\{0,4\}$,
$(14,1)\,\{5,8\}$,
$(14,3)\,\{4,11\}$,
$(14,4)\,\{2,10\}$,
$(14,5)\,\{0,9\}$,
$(14,9)\,\{3,7\}$,
$(14,10)\,\{1,6\}$,
$(15,0)\,\{4,9\}$,
$(15,2)\,\{5,10\}$,
$(15,4)\,\{1,8\}$,
$(15,5)\,\{3,11\}$,
$(15,8)\,\{2,6\}$,
$(15,11)\,\{0,7\}$.\par}
\par\medskip\noindent\textbf{Type $(6,2)^4$ ($b=6$, marked points $6h+4$, $6h+5$), $48$ orbits of $4$.} {\small\raggedright 
$(0,6)\,\{16,19\}$,
$(0,7)\,\{13,22\}$,
$(0,10)\,\{12,21\}$,
$(0,14)\,\{10,20\}$,
$(0,15)\,\{9,23\}$,
$(0,17)\,\{6,18\}$,
$(0,18)\,\{11,15\}$,
$(0,19)\,\{7,17\}$,
$(0,23)\,\{8,14\}$,
$(4,6)\,\{15,21\}$,
$(4,13)\,\{8,18\}$,
$(4,18)\,\{7,14\}$,
$(6,1)\,\{13,23\}$,
$(6,2)\,\{17,21\}$,
$(6,5)\,\{15,19\}$,
$(6,13)\,\{5,20\}$,
$(6,15)\,\{3,22\}$,
$(6,16)\,\{0,18\}$,
$(6,20)\,\{4,14\}$,
$(6,21)\,\{2,16\}$,
$(6,22)\,\{1,12\}$,
$(10,1)\,\{15,18\}$,
$(10,13)\,\{0,21\}$,
$(10,19)\,\{1,14\}$,
$(12,0)\,\{6,23\}$,
$(12,3)\,\{10,21\}$,
$(12,4)\,\{8,19\}$,
$(12,6)\,\{4,20\}$,
$(12,8)\,\{0,22\}$,
$(12,10)\,\{2,18\}$,
$(12,18)\,\{5,9\}$,
$(12,19)\,\{3,11\}$,
$(12,23)\,\{1,7\}$,
$(16,0)\,\{7,20\}$,
$(16,7)\,\{0,19\}$,
$(16,18)\,\{1,8\}$,
$(18,1)\,\{6,17\}$,
$(18,2)\,\{10,13\}$,
$(18,5)\,\{8,12\}$,
$(18,6)\,\{5,14\}$,
$(18,9)\,\{3,16\}$,
$(18,10)\,\{1,15\}$,
$(18,13)\,\{4,9\}$,
$(18,14)\,\{0,11\}$,
$(18,17)\,\{2,7\}$,
$(22,0)\,\{8,13\}$,
$(22,7)\,\{2,14\}$,
$(22,12)\,\{1,9\}$.\par}
\par\medskip\noindent\textbf{Type $6^4$, $72$ orbits of $3$.} {\small\raggedright 
$(0,6)\,\{13,19\}$,
$(0,10)\,\{15,21\}$,
$(0,11)\,\{12,23\}$,
$(0,14)\,\{8,18\}$,
$(0,16)\,\{11,20\}$,
$(0,17)\,\{10,22\}$,
$(0,18)\,\{6,17\}$,
$(0,20)\,\{9,16\}$,
$(0,22)\,\{7,14\}$,
$(1,6)\,\{14,18\}$,
$(1,7)\,\{15,22\}$,
$(1,9)\,\{17,20\}$,
$(1,12)\,\{6,21\}$,
$(1,14)\,\{9,19\}$,
$(1,15)\,\{11,23\}$,
$(1,19)\,\{7,13\}$,
$(1,21)\,\{10,16\}$,
$(1,23)\,\{8,12\}$,
$(2,8)\,\{12,21\}$,
$(2,9)\,\{13,18\}$,
$(2,10)\,\{14,22\}$,
$(2,12)\,\{10,23\}$,
$(2,13)\,\{9,20\}$,
$(2,16)\,\{8,19\}$,
$(2,19)\,\{6,16\}$,
$(2,20)\,\{7,17\}$,
$(2,21)\,\{11,15\}$,
$(3,6)\,\{16,20\}$,
$(3,8)\,\{14,23\}$,
$(3,11)\,\{17,19\}$,
$(3,12)\,\{9,22\}$,
$(3,15)\,\{10,21\}$,
$(3,16)\,\{6,18\}$,
$(3,18)\,\{11,12\}$,
$(3,22)\,\{8,13\}$,
$(3,23)\,\{7,15\}$,
$(4,7)\,\{16,18\}$,
$(4,10)\,\{17,23\}$,
$(4,11)\,\{13,20\}$,
$(4,13)\,\{11,21\}$,
$(4,15)\,\{7,22\}$,
$(4,17)\,\{6,19\}$,
$(4,19)\,\{9,15\}$,
$(4,20)\,\{8,14\}$,
$(4,22)\,\{10,12\}$,
$(5,7)\,\{14,21\}$,
$(5,8)\,\{13,22\}$,
$(5,9)\,\{15,19\}$,
$(5,13)\,\{10,18\}$,
$(5,14)\,\{6,20\}$,
$(5,17)\,\{7,23\}$,
$(5,18)\,\{8,16\}$,
$(5,21)\,\{9,12\}$,
$(5,23)\,\{11,17\}$,
$(18,1)\,\{7,12\}$,
$(18,2)\,\{11,16\}$,
$(18,4)\,\{10,13\}$,
$(18,7)\,\{1,17\}$,
$(18,9)\,\{3,14\}$,
$(18,11)\,\{2,15\}$,
$(18,12)\,\{5,8\}$,
$(18,15)\,\{0,6\}$,
$(18,17)\,\{4,9\}$,
$(21,0)\,\{9,17\}$,
$(21,3)\,\{10,14\}$,
$(21,4)\,\{6,15\}$,
$(21,6)\,\{1,12\}$,
$(21,8)\,\{5,16\}$,
$(21,10)\,\{4,13\}$,
$(21,13)\,\{0,8\}$,
$(21,14)\,\{3,7\}$,
$(21,17)\,\{2,11\}$.\par}
\par\medskip\noindent\textbf{Type $10^4$, $40$ orbits of $15$.} {\small\raggedright 
$(0,12)\,\{28,32\}$,
$(0,13)\,\{26,39\}$,
$(0,14)\,\{24,36\}$,
$(0,15)\,\{27,38\}$,
$(0,19)\,\{21,30\}$,
$(0,20)\,\{17,35\}$,
$(0,24)\,\{13,31\}$,
$(0,25)\,\{12,34\}$,
$(0,26)\,\{11,37\}$,
$(0,29)\,\{16,33\}$,
$(0,30)\,\{10,20\}$,
$(0,32)\,\{18,23\}$,
$(0,34)\,\{14,29\}$,
$(0,36)\,\{19,22\}$,
$(0,38)\,\{15,25\}$,
$(5,12)\,\{26,35\}$,
$(5,13)\,\{20,33\}$,
$(5,15)\,\{25,37\}$,
$(5,17)\,\{22,34\}$,
$(5,18)\,\{24,31\}$,
$(5,22)\,\{16,32\}$,
$(5,23)\,\{13,36\}$,
$(5,24)\,\{19,38\}$,
$(5,26)\,\{17,30\}$,
$(5,29)\,\{12,39\}$,
$(5,31)\,\{18,29\}$,
$(5,33)\,\{14,28\}$,
$(5,35)\,\{11,27\}$,
$(5,37)\,\{10,23\}$,
$(5,39)\,\{15,21\}$,
$(30,5)\,\{19,28\}$,
$(30,15)\,\{4,23\}$,
$(30,20)\,\{7,11\}$,
$(33,0)\,\{11,28\}$,
$(33,10)\,\{3,24\}$,
$(33,25)\,\{6,19\}$,
$(36,5)\,\{14,21\}$,
$(36,15)\,\{5,28\}$,
$(36,20)\,\{3,16\}$,
$(39,0)\,\{15,22\}$.\par}
\par\medskip\noindent\textbf{Type $14^4$, $56$ orbits of $21$.} {\small\raggedright 
$(0,14)\,\{39,44\}$,
$(0,15)\,\{41,51\}$,
$(0,20)\,\{32,53\}$,
$(0,21)\,\{38,54\}$,
$(0,22)\,\{30,42\}$,
$(0,25)\,\{34,47\}$,
$(0,27)\,\{35,50\}$,
$(0,29)\,\{19,49\}$,
$(0,30)\,\{17,55\}$,
$(0,33)\,\{23,48\}$,
$(0,34)\,\{21,43\}$,
$(0,38)\,\{16,52\}$,
$(0,39)\,\{14,46\}$,
$(0,41)\,\{22,45\}$,
$(0,42)\,\{25,40\}$,
$(0,46)\,\{20,36\}$,
$(0,47)\,\{15,29\}$,
$(0,52)\,\{24,33\}$,
$(0,53)\,\{18,28\}$,
$(0,54)\,\{27,31\}$,
$(0,55)\,\{26,37\}$,
$(7,14)\,\{32,42\}$,
$(7,17)\,\{40,51\}$,
$(7,18)\,\{38,44\}$,
$(7,19)\,\{36,43\}$,
$(7,21)\,\{37,47\}$,
$(7,22)\,\{28,46\}$,
$(7,26)\,\{31,50\}$,
$(7,29)\,\{20,48\}$,
$(7,30)\,\{19,52\}$,
$(7,34)\,\{27,55\}$,
$(7,37)\,\{16,45\}$,
$(7,39)\,\{23,54\}$,
$(7,40)\,\{17,49\}$,
$(7,41)\,\{26,53\}$,
$(7,42)\,\{15,41\}$,
$(7,43)\,\{22,39\}$,
$(7,44)\,\{24,30\}$,
$(7,45)\,\{14,29\}$,
$(7,49)\,\{18,34\}$,
$(7,50)\,\{25,33\}$,
$(7,52)\,\{21,35\}$,
$(42,1)\,\{19,40\}$,
$(42,4)\,\{22,35\}$,
$(42,5)\,\{15,39\}$,
$(42,6)\,\{20,32\}$,
$(42,8)\,\{24,36\}$,
$(42,9)\,\{18,38\}$,
$(42,10)\,\{17,28\}$,
$(49,0)\,\{21,28\}$,
$(49,5)\,\{20,38\}$,
$(49,6)\,\{18,31\}$,
$(49,8)\,\{25,30\}$,
$(49,9)\,\{22,32\}$,
$(49,10)\,\{24,40\}$,
$(49,12)\,\{17,39\}$.\par}
\end{document}